\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr,tikz}
\definecolor{ink}{gray}{0.11}
\definecolor{sea}{gray}{0.24}
\definecolor{slate}{gray}{0.18}
\definecolor{mist}{gray}{0.95}
\newcommand{\runningtitle}{Observation and reconstruction}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Foundations of Observation and Reconstruction of Mathematical Structures},
  pdfkeywords={decision trees, test cover, induced matching, common answers, homometric sets}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\imn}{\nu_{\mathrm{ind}}}
\newcommand{\mns}{\operatorname{Min}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Foundations of Observation and Reconstruction\\of Mathematical Structures}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
An unknown object is observed through a finite list of queries. Each
object allows a set of correct answers. Suppose two observation systems
agree on which fixed sets of queries suffice, even when the objects
are restricted to an arbitrary subset. How different can their optimal
adaptive costs be? For a fixed finite task with no globally valid
answer, the supremum of the ratio over feasible systems with common
positive prices equals the induced matching number of the hypergraph
of minimal sets of objects with no common answer. For single-valued
targets the two systems have equal adaptive costs. For convex answer
sets in $\mathbb R^n$ the sharp universal factor is $n$. We also give
a sharp depth bound for unit prices and bounded reply alphabets.

For exact identification in binary tables, counting how often each
set of columns occurs as the difference of two rows loses essential
information. We construct pairs of tables with identical counts whose
adaptive depths attain opposite extremes, from the information bound
to the full number of columns. Even the multiset of fiber sizes on
every labeled projection leaves an unbounded additive gap.
\end{abstract}


\section{Introduction}\label{sec:intro}
Suppose the unknown object is one of the vertices of a known tree. A query
chooses an edge and reports on which side of the cut the object lies. Every
fixed design must use every edge, since only that edge separates its endpoints.
On a path one can choose the next cut by binary search. On a star the center
cannot be certified until every edge has been queried. Even the number of
possible records for each fixed set of $j$ edges is the same in both trees,
namely $j+1$.

What additional information would make such a discrepancy impossible?
One can retain the number of pairs separated by each combination of queries.
Alternatively, one can keep the identities of the candidates and ask which
fixed designs work on each subfamily. These two choices lead to different
answers. The distinction matters whenever a structure is known only through
partial readings.

\subsection{Two comparisons}
Each candidate $x$ has a nonempty set $A_x$ of acceptable outputs.
If $A_x=\{T(x)\}$, the goal is exact recovery of $T$, which may be an
invariant of $x$. If $A_x$ is a closed ball, the goal is recovery within a
prescribed error. A \emph{restriction} to $V$ means that the observer knows in
advance that $x\in V$. A fixed design chooses all labels in advance. An
adaptive strategy may use the preceding replies. Costs are positive and
additive, and adaptive costs are deterministic worst-case costs.

\Needspace{10\baselineskip}
\lead{Keeping candidate identities}
For finite $X$, let $\CC$ consist of the inclusion-minimal sets of candidates
with no common acceptable output. An induced matching is a collection of
disjoint edges of $\CC$ whose union contains no other edge. Write $r$ for
its maximum size. Suppose the task is nontrivial and two systems agree on
the sufficiency of every fixed design on every restriction. Write $Q_P$ for the minimum worst-case cost of a
deterministic adaptive strategy in system $P$. We prove
\[
        \sup_{P,R,w} \frac{Q_R}{Q_P}=r ,
\]
with the task fixed and the feasible systems $P,R$ and their common price vector $w$
allowed to vary (Theorem~\ref{thm:ratio}). If both systems have unit costs and the
first has depth $D$ and at most $k$ replies per query, the second has depth at most
$\sum_{\ell=0}^{D-1}\min\{k^\ell,r\}$, sharp for every triple of positive integer parameters with $k\ge2$ when the task may vary
(Theorem~\ref{thm:width}). For a single-valued nonconstant target, $r=1$.
For convex answer sets in $\RR^n$ the sharp universal factor is $n$
(Corollary~\ref{cor:dimension}).

\lead{Keeping pair counts}
For binary tables one can list the minimal sets of columns on which two
rows differ. A stronger summary counts pairs for \emph{each} exact difference
set. Theorem~\ref{thm:plane} gives tables with identical counts at both extremes
of adaptive depth. For example, two tables of $272$ rows and $24$ columns
require $24$ and $9$ queries. Proposition~\ref{prop:sizes} gives a further
separation even when the sizes of all fibers of every projection are known
up to permutation. These comparisons isolate the effect of forgetting which rows give rise to a difference.

\lead{A four-object example}
A simple example explains why allowing several answers changes the problem.
Let the candidates be $a_0,a_1,b_0,b_1$. An output is a pair of bits
$(u,v)$. Candidate $a_j$ requires $u=j$ and candidate $b_j$ requires $v=j$.
The only minimal conflicts are $\{a_0,a_1\}$ and $\{b_0,b_1\}$.
Both systems have unit-price tests for equality to $a_1$ and to $b_1$.
A third query, costing $0<\varepsilon<1$, distinguishes the two letters
in $P$ and is constant in $R$. That query splits neither conflict, so
it changes no fixed sufficiency decision on any subset. In $P$ one can
learn the letter and then test the appropriate subscript for total cost
$1+\varepsilon$. In $R$ the all-negative path requires both singleton tests,
so $Q_R=2$. In $P$ starting with either singleton test can leave the other
conflict intact, so $Q_P=1+\varepsilon$. The ratio approaches two as $\varepsilon$ decreases to
zero. The cheap query helps decide \emph{which} other query to ask.

\subsection{Relation to earlier work}
For binary exact identification the fixed problem is the test cover problem
\cite{test}. Discernibility matrices record the attributes separating each
pair \cite{sr}. Intersections of attribute equivalences are also used to
describe functional dependencies via pattern structures \cite{bkn}.
The duality between minimal obstructions and minimal hitting sets is the
classical blocker duality for clutters \cite{ef}.

For finite tables with many-valued decisions, Moshkov and Zielosko
\cite{mz} and Azad et al.~\cite[Sec.~II]{acz} use
\emph{boundary subtables}. In our notation their exact tests split every
member of $\CC$. A related formulation assigns to an output $z$ its
decision region $\{x:z\in A_x\}$. Javdani et al.~\cite[Theorem~1]{jav}
give a hyperedge-cutting criterion and analyze a Bayesian policy for
overlapping regions. Ostonov and Moshkov \cite{om} compare regular and
oblivious decision trees over closed classes of tables. General query
learning also provides complexity bounds in terms of combinatorial
dimensions \cite{bal}. For a single-valued target, Cicalese, Laber
and Saettler \cite{cls} study decision trees optimized for worst and
expected cost. Bshouty and Makhoul \cite{bm} study the minimum-height
tree problem for identifying a row of a given binary table.

We use the fixed test criterion as a starting point. Our comparison holds
the decision task fixed and varies the reply partitions subject to the same
test data on every restriction. The induced matching number measures the
largest loss from that variation. The second comparison fixes a translation
invariant of the whole table, the binary $2$-deck \cite{pebody}. It concerns
the number of coordinate readings required to identify a row of a known
table. The distinction is important. For exact identification,
the difference set of each \emph{named} pair already determines every
query partition up to renaming the replies. Counting pairs with a given
difference set discards those names.

\section{Fixed observations}\label{sec:fixed}
Let $X$ be a nonempty set, $I$ a finite label set of size $m$, and
$P_i:X\to Y_i$ a deterministic, everywhere defined observation for each
$i\in I$. Query $i$ has price $w_i>0$. All systems in this paper are
noiseless. We impose no algebraic, continuity or computability requirement
on the decoder. A family of output sets $\varnothing\ne A_x\subseteq Z$
specifies the task. Call $U\subseteq X$ \emph{compatible} if
$\bigcap_{x\in U}A_x\ne\varnothing$, with the empty intersection taken to
be $Z$. An incompatible set is a \emph{conflict}.

For $J\subseteq I$, put $P_J(x)=(P_i(x))_{i\in J}$ and write
$K_i=\ker P_i$ for equality of replies. On a restriction $V$ we need only
consider the nonempty fibers of $P_J|_V$. A fixed design $J$ is sufficient
on $V$ precisely when each such fiber is compatible. Indeed, the output on a
record must belong to the intersection of the corresponding answer sets,
and choosing one point in each intersection gives a decoder. For infinitely
many fibers we use the usual axiom of choice.
For $A_x=\{T(x)\}$ this says exactly that
\begin{equation}\label{eq:ker}
 T|_V=g\circ P_J|_V
 \quad\Longleftrightarrow\quad
 (V\times V)\cap\bigcap_{i\in J}K_i\subseteq\ker T,
\end{equation}
where the left side asserts existence of $g$ on attainable records.
The same compatibility test applies at each leaf of a decision tree.

\lead{Conflicts and their supports}
For a nonempty set $S\subseteq X$ write
\[
 D_P(S)=\{i\in I:P_i\text{ is nonconstant on }S\},\quad
 \HH_P(V)=\mns_{\subseteq}\{D_P(S): S\subseteq V,\ S\text{ a conflict}\}.
\]
Here $\mns_{\subseteq}$ keeps distinct minimal sets of labels. For finite
$X$, let $\CC$ consist of the minimal conflicts, which are sets of candidates.
Every conflict in $V$ contains a member of $\CC[V]=\{S\in\CC:S\subseteq V\}$.
Thus it suffices to take supports of these edges when forming $\HH_P(V)$.

\begin{theorem}[Fixed designs and prices]\label{thm:fixed}
A design $J$ suffices on $V$ if and only if it meets every member of
$\HH_P(V)$. Its minimum possible cost is therefore
\[
 F_P(V;w)=\min\left\{\sum_{i\in J}w_i:
           J\subseteq I,\ J\cap H\ne\varnothing\text{ for all } H\in\HH_P(V)\right\}.
\]
For two problems with the same label set, the following data determine each
other.
\begin{enumerate}[label=(\roman*)]
\item The family of minimal supports.
\item The family of sufficient designs.
\item The optimum fixed cost for every price vector in $\{1,m+1\}^I$.
\end{enumerate}
In particular, agreement in (iii) implies agreement at all positive prices.
\end{theorem}

\begin{proof}
An insufficient design leaves some conflict in a single fiber. Equivalently,
its complement contains the support of some conflict. Since $I$ is finite,
that support contains a minimal one. Consequently the maximal insufficient
designs are exactly the complements of the minimal supports. This proves the
first assertion and the equivalence of (i) and (ii). Minimization gives
(iii). To test a prescribed $J$ from (iii), charge one on $J$ and $m+1$
elsewhere. The optimum is at most $|J|$ exactly when some subset of $J$
suffices, equivalently when $J$ suffices.
\end{proof}

The conventions are $F=0$ for $\HH=\varnothing$ and $F=+\infty$ for
$\HH=\{\varnothing\}$. In the first case there is a common answer without
any observations. In the second, even the full menu fails. In the exact
case it suffices to use the pairs $x,y$ with $T(x)\ne T(y)$, since every
conflict contains such a pair. For general output sets even a finite
conflict can require three candidates, as for $\{1,2\},\{2,3\},\{1,3\}$.
With $X=\mathbb N$ and $A_n=[n,\infty)\subseteq\RR$, every finite
subfamily has a common answer and the entire family has none. This is why
the definition with arbitrary conflicts is useful.

\begin{corollary}[Transfer to a subfamily]\label{cor:transfer}
For $Y\subseteq X$, the fixed optimum on $Y$ agrees with that on $X$ at
every positive price vector precisely when every conflict $S\subseteq X$
admits a conflict $U\subseteq Y$ with $D_P(U)\subseteq D_P(S)$.
\end{corollary}
\begin{proof}
Under the condition, any design that splits the conflicts in $Y$ splits
those in $X$. Restriction gives the reverse implication. Conversely, if
$S$ violates the condition, $I\setminus D_P(S)$ suffices on $Y$ and fails
on $X$. Apply Theorem~\ref{thm:fixed}.
\end{proof}
The witness $U$ need not be a subset of $S$. Only its support matters.

\subsection{Recovering the supports from kernels}
Put $K_J=\bigcap_{j\in J}K_j$, with $K_\varnothing=X\times X$, and let
$\LL=\{K_J:J\subseteq I\}$, ordered by inclusion. A state $B\in\LL$ is
\emph{ambiguous} if some equivalence class of $B$ is a conflict. Otherwise
it is terminal. Write $\sigma(B)=\{i:B\nsubseteq K_i\}$.

\begin{proposition}[Kernel representation]\label{prop:ker}
The map $B\mapsto\sigma(B)$ takes the minimal ambiguous elements of $\LL$
bijectively to $\HH_P(X)$. For exact identification with jointly injective
observations these elements are the immediate successors of equality.
\end{proposition}
\begin{proof}
Every $B\in\LL$ equals $\bigcap_{i:B\subseteq K_i}K_i$. Thus
$B\subseteq B'$ if and only if $\sigma(B)\subseteq\sigma(B')$.
For each conflict $S$ the least element of $\LL$ placing all members of $S$ in one class is
\[
                   B_S=K_{I\setminus D_P(S)}.
\]
It is ambiguous since $S\times S\subseteq B_S$. For $i\in D_P(S)$
a pair in $S$ witnesses $B_S\nsubseteq K_i$, whereas all other kernels
contain $B_S$ by construction. Hence $\sigma(B_S)=D_P(S)$.
Conversely every ambiguous $B$ contains $B_S$ for any incompatible class
$S$ of $B$. Taking minimal elements proves the bijection. In the indicated
identification problem equality is the unique terminal state.
\end{proof}

\lead{Optimization and certificates}
Suppose the full menu suffices. Starting at $K_\varnothing$, draw an edge
of price $w_i$ from each ambiguous $B$ to $B\cap K_i$ whenever this is a
strict decrease. Every ambiguous state has such an edge. The exact fixed
optimum is $L(K_\varnothing)$, where $L=0$ at terminal states and
\begin{equation}\label{eq:fixed}
 L(B)=\min_{i\in\sigma(B)}\bigl(w_i+L(B\cap K_i)\bigr)
 \qquad (B\text{ ambiguous}).
\end{equation}
A label giving no decrease now remains redundant at every descendant.
Omit such steps from a sufficient design and stop at the first terminal
state. Conversely every such path gives a sufficient design. This proves
\eqref{eq:fixed}. A proposed lower bound $l$ can be certified by checking
$l=0$ at terminal states and $l(B)\le w_i+l(B\cap K_i)$ on every edge.
Summing along any path proves the bound, and a path of cost
$l(K_\varnothing)$ proves optimality. An ambiguous state is minimally ambiguous
exactly when all its outgoing edges lead to terminal states. Thus with $b$
ambiguous states, at most $mb$ single-kernel intersections suffice for both
tasks, apart from representing, testing and comparing states.

\begin{theorem}[Height bound]\label{thm:height}
Suppose $K_I$ is terminal. Let $h\ge1$ be the maximum number of strict
steps in a descending chain in $\LL$. Then
\[
 b\le \sum_{j=0}^{h-1}\binom mj,\qquad
 |\HH_P(X)|\le\binom{m}{\min\{h-1,\lfloor m/2\rfloor\}}.
\]
For each $1\le h\le m$, both bounds are individually attainable on finite
candidate sets with single-valued targets.
\end{theorem}
\begin{proof}
An ambiguous intersection can be generated by at most $h-1$ labels. Discard
redundant intersections as they occur and note that at least one further
strict step remains. This gives the first bound. Choose one such generating
set per minimal ambiguous state. Comparable generating sets give comparable
intersections, so these sets form an antichain. A uniformly random
permutation of $I$ has at most one of them as an initial segment. A given
$j$-set occurs with probability $1/\binom mj$. Summing and applying
Proposition~\ref{prop:ker} proves the second bound.

To attain the first bound, choose a prime $p>m$ and $m$ distinct
nodes in $\FF_p$. Read evaluations of a polynomial of degree at most
$h-1$ and recover the polynomial. The height is $h$ by interpolation.
Every set of fewer than $h$ nodes gives an ambiguous kernel, and all these
kernels are distinct. Indeed, the zero polynomial and the product of the
linear factors for the selected nodes agree exactly there.

For the second bound put $k=\min\{h-1,\lfloor m/2\rfloor\}$ and $s=h-k-1$.
A candidate consists of a polynomial of degree at most $k$ over the same
field and $s$ independent bits. The target is the polynomial. Read the
same evaluations, with $s$ designated nodes also returning one distinct
bit each. Exactly the designs of size at least $k+1$ suffice, by
interpolation and the existence of a nonzero polynomial of degree at most
$k$ vanishing on any $k$ given nodes. Hence the minimal supports are all
complements of $k$-sets. Along a descending chain each strict step either
increases the rank of the evaluation constraints or fixes agreement on a
new bit. Indeed each kernel is the product of a linear evaluation kernel
and bitwise agreement on the designated nodes that were read. The sum of these increases is at most $k+1+s=h$. There are
$m-s\ge k+1$ ordinary nodes, so reading $k+1$ of them followed by the
$s$ designated nodes attains that height.
\end{proof}

\begin{example}[Three observations on a group]
For $X=\mathbb Z^2$, observe $a,b,a+b$ and recover $(a,b)$. The three
single-label kernels are pairwise incomparable, and the intersection of
any two is equality. The minimal supports are the three two-element sets.
The two cheapest readings suffice, and with unit prices the adaptive depth
is also two since no first reply identifies its input. Only the kernels
generated by the given observations enter the calculation.
\end{example}

\section{Adaptive costs on a fixed task}\label{sec:adaptive}
From now on $X$ is finite. A deterministic strategy queries labels at the
internal nodes of a tree. At each leaf it outputs an answer common to all
candidates reaching that leaf. Let $Q_P(V;w)$ be the minimum worst-case
path cost for the restriction to $V$. We often omit $w$. For compatible $V$
this cost is zero. Otherwise, writing $V_{i,a}=\{x\in V:P_i(x)=a\}$, we have
\begin{equation}\label{eq:adaptive}
 Q_P(V)=\min_{i\in D_P(V)}
        \left(w_i+\max_{a\in P_i(V)}Q_P(V_{i,a})\right).
\end{equation}
Here and below a menu is \emph{feasible} on $V$ if the full set of
queries suffices there. An empty minimum is infinite. Any first query that is constant on $V$ can
be removed. Each remaining choice has strictly smaller children, and every
displayed reply is possible. Induction on $|V|$ therefore gives the
recurrence. In particular $Q_P(V)\le F_P(V)$, and the two costs are finite
simultaneously. An incompatible full-record fiber follows a single path in
every tree. In \eqref{eq:fixed} the state retains all equivalence classes,
whereas in \eqref{eq:adaptive} the next state depends on the reply.

\subsection{What the restrictions record}
Let $P$ and $R$ have the same candidates, task, labels and prices. Their
reply alphabets may differ. Consider the condition
\begin{equation}\label{eq:dominance}
              D_P(S)\subseteq D_R(S)\qquad(S\in\CC).
\end{equation}
Thus a label splitting a minimal conflict in $P$ also splits it in $R$.
Condition~\eqref{eq:dominance} is equivalent to requiring that every fixed design sufficient for $P$
on any $V\subseteq X$ is sufficient for $R$ there. One implication follows
by hitting all conflict supports. For the converse take $V=S\in\CC$.
Every proper subset of $S$ is compatible, so a single label suffices on $S$
precisely when it splits $S$. Consequently agreement on all restrictions is
equivalent to equality in \eqref{eq:dominance} on each edge. By
Theorem~\ref{thm:fixed}, knowing the fixed optimum at the indicated two
price levels on each restriction gives the same information.

Write $r(V)=\imn(\CC[V])$ for the maximum number of pairwise disjoint
edges of $\CC[V]$ whose union contains no other edge of $\CC[V]$.
Thus $r(V)=0$ precisely when $V$ is compatible. For $W\subseteq V$ we have $r(W)\le r(V)$ because an extra edge
inside the union of a matching in $W$ would itself lie in $W$. If $W$ is partitioned into blocks $W_b$ with every
edge of $\CC[W]$ lying in a single block, then
\begin{equation}\label{eq:add}
                      r(W)=\sum_b r(W_b).
\end{equation}
Induced matchings in the blocks can be joined, and an induced matching in
$W$ separates into induced matchings in the blocks.

\begin{lemma}[Simulation]\label{lem:sim}
Assume \eqref{eq:dominance}. Suppose a $P$-tree on an incompatible $V$
has worst-case cost $L$ and first label $i$. There is an $R$-tree on $V$
of cost at most
\begin{equation}\label{eq:sim}
                     w_i+r(V)(L-w_i).
\end{equation}
If each $P$-query has at most $k$ replies, the simulation asks at most
$\min\{k^\ell,r(V)\}$ queries from level $\ell$ of the original tree along
any execution, the root being level zero.
\end{lemma}

\begin{proof}
We argue by induction on the height of the given tree. A compatible
candidate set needs no queries. This also covers every leaf of a correct
tree. When restricting a subtree, remove empty branches but retain nodes
with only one possible reply, so that levels keep their original numbers.
For an incompatible set $V$, ask the root label $i$ in $R$. For the
observed reply $a$ put
\[
         W=V\cap R_i^{-1}(a),\qquad W_b=W\cap P_i^{-1}(b)
                         \quad(b\in P_i(V)).
\]
Every edge inside $W$ lies in a single $W_b$. Indeed, an edge meeting two
blocks would be split by $P_i$ and left intact by $R_i$, contrary to
\eqref{eq:dominance}. Hence $\sum_b r(W_b)=r(W)\le r(V)$.

Run the child simulations in sequence on the incompatible $W_b$, using
the corresponding $P$-subtrees. The actual candidate need not belong to
a particular block. Track the candidates of that block consistent with
its own simulation and stop it as soon as none remain. Just before an
impossible reply some member of the block still realizes the prefix.
The sequence of queries up to and including this last query is therefore
a prefix of an execution on that member. Both the cost and the number
of queries at each level obey the same bounds as on a possible execution.
Earlier replies from other blocks may be ignored. Repeated readings may
be cached.

At the end, intersect $W$ with the constraints from the entire actual
transcript. The survivors in each block form a compatible set by induction
on tree height. An incompatible union would contain a minimal conflict,
and that edge would have to lie in one block. Thus the survivors admit a
common answer. Choose it from the intersection of their answer sets. Outputs proposed
separately by the child simulations need not agree.

Each nonempty child subtree restricted to $W_b$ has cost at most $L-w_i$.
Inductively its simulation costs at most $r(W_b)(L-w_i)$, using zero for a
compatible block. Summation proves \eqref{eq:sim}, which is itself at most
$r(V)L$. For a fixed execution let $N_\ell(V)$ count the simulated
queries at relative level $\ell$, counting zero on compatible blocks.
At an incompatible root $N_0(V)=1$. There are at most $k$ nonempty
children. Induction and \eqref{eq:add} give
\[
 N_{\ell+1}(V)\le\sum_b\min\{k^\ell,r(W_b)\}
        \le\min\{k^{\ell+1},r(W)\}\le\min\{k^{\ell+1},r(V)\}.
\]
This proves the level bound, including executions aborted in a block.
\end{proof}

\begin{theorem}[Exact worst-case ratio]\label{thm:ratio}
Fix a finite task with $\CC\ne\varnothing$, and put $r=r(X)$. Over all
pairs of feasible finite menus on a common label set $I$ with a common
positive price vector $w$, subject to $D_P(S)=D_R(S)$ for every
$S\in\CC$, we have
\[
                         \sup_{P,R,w}\frac{Q_R(X;w)}{Q_P(X;w)}=r .
\]
The label set and prices may vary between pairs. The supremum is
unchanged if each query has at most three replies.
For $r>1$ the ratio is strictly less than $r$ for each individual pair.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:sim} to an optimal $P$-tree. Its first query costs
$w_i>0$, giving $Q_R\le rQ_P-(r-1)w_i$. When $r=1$, identical feasible
menus attain equality.

Suppose $r\ge2$. Take an induced matching $S_1,\ldots,S_r$ and put
$U=\bigcup_j S_j$. In each $S_j$ choose $x_j$ and use in both systems the
unit-price test for equality to $x_j$. All other labels together cost
$\varepsilon>0$, divided into positive prices. These labels are the
following.
\begin{enumerate}[label=(\alph*)]
\item Give the $r$ edges distinct binary codes of length
$\lceil\log_2 r\rceil$. For each position a $P$-query returns that bit
on $S_j$, and its $R$-counterpart returns zero everywhere in $U$.
Both return $2$ outside $U$.
\item In both systems include an equality test for each $x\notin U$.
\end{enumerate}
Each code query is constant on each $S_j$. Every other minimal conflict
either crosses the boundary of $U$ or lies outside $U$, and the code
queries split it in both systems or in neither, respectively. This proves
agreement on every restriction.

In $P$ the cheap queries identify the edge or the outside candidate.
One further test splits the edge into compatible proper subsets. Thus
$Q_P\le1+\varepsilon$. In $R$, follow the replies of a candidate in
$U\setminus\{x_1,\ldots,x_r\}$. Each untested $S_j$ survives intact, so
all $r$ unit-price tests are necessary. They and the cheap labels also
give a feasible fixed design. Letting $\varepsilon$ tend to zero proves
the lower bound.
\end{proof}

\begin{corollary}[Single-valued targets]\label{cor:single}
For a single-valued target, equality of fixed sufficiency on every
restriction implies equality of adaptive costs on every restriction for
every common positive price vector.
\end{corollary}
\begin{proof}
On a restriction with nonconstant target the conflict graph is complete
multipartite, with the target fibers as parts. Two disjoint edges always
have an additional edge on their union. Thus $r=1$ and the simulation
applies in both directions if feasible. Infeasibility is shared. On
constant restrictions both costs vanish.
\end{proof}

\subsection{Binary replies for pair conflicts}
The third reply in Theorem~\ref{thm:ratio} has a specific role. With
binary replies, a query can be recovered from another on a connected
component of a graph if they split exactly the same edges there.

\begin{proposition}\label{prop:binary}
Suppose all minimal conflicts are pairs, with at least one edge. If both
systems are restricted to binary queries, the supremum in
Theorem~\ref{thm:ratio} is the number $c$ of connected components
containing an edge.
\end{proposition}
\begin{proof}
Encode the replies by zero and one. For each label $i$, the function
$P_i\oplus R_i$ takes equal values at the endpoints of every edge, hence
is constant on each component. Within a component one can run a $P$-tree
using $R$-queries by flipping the prescribed bits. Run this procedure for
each nontrivial component, stopping on an impossible local transcript as
in Lemma~\ref{lem:sim}. The survivors contain no edge, so the cost is at
most $cQ_P$.

For $c\ge2$ choose one edge in each nontrivial component. Use a unit-price
singleton test for one endpoint of each chosen edge. Give entire components
distinct cheap binary codes in $P$ and use constant code bits in $R$.
In both systems include cheap singleton tests for all vertices outside
the union of the $c$ chosen edges. All cheap labels together cost $\varepsilon$.
Code bits split no edges. The cheap labels in $P$ leave at most one
selected pair, whereas in $R$ the all-negative singleton replies require
testing all $c$ pairs. This gives the lower bound by taking
$\varepsilon\downarrow0$. Identical menus suffice for $c=1$.
\end{proof}
For example, the path on five vertices has $c=1$ and $r=2$. Its two end
edges form an induced matching. Such tasks exist because any antichain
of sets of size at least two can serve as $\CC$. Take the outputs to be
the maximal subsets containing no edge and let each candidate accept the
outputs containing it.

\subsection{Approximate reconstruction in Euclidean space}
A tolerance requirement on a map $T:X\to\RR^n$ corresponds to taking
$A_x$ to be the closed ball of radius $\varepsilon$ about $T(x)$.
Here the dimension limits the number of conflicts one can separate
from one another. The geometric inequality below is a special case of
the Leray property of nerves of convex sets \cite{weg}. On the union of
an induced matching the family of compatible subsets is the join of the
simplex boundaries on the edges, a sphere of dimension
$\sum_j(|S_j|-1)-1$. The Leray property forces this dimension to be
less than $n$. We give an elementary proof as well.

\begin{corollary}[Dimension bound]\label{cor:dimension}
If the answer sets are convex subsets of $\RR^n$, $n\ge1$, every induced
matching $S_1,\ldots,S_s$ satisfies
\begin{equation}\label{eq:dimension}
                \sum_{j=1}^s (|S_j|-1)\le n .
\end{equation}
Consequently $Q_R\le nQ_P$ for feasible menus satisfying
\eqref{eq:dominance}. For each fixed dimension $n$, the supremum of $Q_R/Q_P$ over all such
nontrivial tasks and feasible menu pairs is $n$. This remains true for
equal-radius Euclidean balls, binary replies and agreement on every
restriction.
\end{corollary}
\begin{proof}
For each choice $\sigma$ of one omitted candidate in every $S_j$,
the remaining candidates in their union have a common answer $y_\sigma$,
since they contain no edge. Replace each $A_x$ in the union by the convex
hull $H_x$ of the points $y_\sigma$ for which $x$ was retained.
These compact nonempty sets lie in $A_x$ and keep the indicated witnesses.

In each block $S_j$, choose $p_x\in H_x$ minimizing
$\sum_{x\in S_j}\|p_x-\bar p_j\|^2$, where $\bar p_j$ is their mean.
Set $v_x=p_x-\bar p_j$ and $f_x(y)=\langle v_x,y-p_x\rangle$.
Moving $p_x$ toward $y\in H_x$ gives one-sided derivative $2f_x(y)$,
so $f_x\ge0$ on $H_x$. Moreover
\[
 \sum_{x\in S_j} v_x=0,\qquad
 \sum_{x\in S_j} f_x(y)=-\sum_{x\in S_j}\|v_x\|^2<0
\]
for every $y$, since the sets in the block have no common point.

If \eqref{eq:dimension} failed, the space of coefficients $\lambda_x$
summing to zero on each block would have dimension greater than $n$.
Choose a nonzero such vector with $\sum_x\lambda_xv_x=0$. Then
$\sum_x\lambda_x f_x(y)$ is constant in $y$. Omit a minimizer of
$\lambda_x$ in each block. At the resulting $y_\sigma$, each block sum
$\sum_{x\in S_j}\lambda_x f_x(y_\sigma)$ is at least
$(\min_{x\in S_j}\lambda_x)\sum_{x\in S_j} f_x(y_\sigma)$, since all
retained terms have $f_x(y_\sigma)\ge0$. This bound is nonnegative and
is positive in every nonzero block. Omitting maximizers instead gives
a strictly negative total by the reverse inequality, a contradiction.

Thus $r\le n$ and Lemma~\ref{lem:sim} applies for a nontrivial task.
For sharpness take as centers the $2n$ signed coordinate
vectors $\pm e_j$ and take a common radius $\sqrt{1-1/n}<\varepsilon<1$.
Opposite balls are disjoint. Choosing one sign for each coordinate gives
$n$ centers whose mean is at distance $\sqrt{1-1/n}$ from each of them. Thus the only minimal
conflicts are the $n$ opposite pairs. Apply Proposition~\ref{prop:binary}.
\end{proof}

\section{A sharp bound for unit costs}\label{sec:unit}
A bound on the number of replies limits how fast a strategy can distinguish
the conflicts that require separate work. The first query is paid for only
once, even if the task admits a large induced matching.

\begin{theorem}[Depth and branching]\label{thm:width}
Assume \eqref{eq:dominance}, unit prices and at most $k\ge2$ replies per
$P$-query. If $D=Q_P(X)<\infty$ and $r=r(X)$, then
\begin{equation}\label{eq:levels}
                 Q_R(X)\le \sum_{\ell=0}^{D-1}\min\{k^\ell,r\}.
\end{equation}
For all integers $k\ge2$, $D\ge1$ and $r\ge1$ there is a finite task attaining
equality with agreement on every restriction. In the example $R$ has
binary replies and all minimal conflicts are pairs.
\end{theorem}
\begin{proof}
If $D=0$ the task is compatible and both sides vanish. Otherwise the
upper bound is the level count of Lemma~\ref{lem:sim}. For sharpness,
form $r$ groups, indexed by $j=0,\ldots,r-1$, each with a base candidate
and $D$ variants, numbered $0,\ldots,D-1$. An output chooses one candidate
from each group, and a candidate accepts the output if chosen. The conflict
graph is a disjoint union of $r$ cliques, with induced matching number $r$.

Give group $j$ a word $p_j$ of length $D$ consisting of its first $D$
base-$k$ digits, least significant first, using leading zeros in the usual
integer representation when necessary. Words may repeat. Use one query
label for each distinct prefix of length $\ell<D$ of these words, including
the empty prefix. There are $\min\{k^\ell,r\}$ such labels of length
$\ell$, since they represent the residues of $0,\ldots,r-1$ modulo $k^\ell$.

In $R$ every base has all replies zero. Variant $\ell$ of group $j$ changes
just the label for its length-$\ell$ prefix from zero to one. In $P$ the
base of group $j$ answers at its length-$\ell$ prefix with digit $\ell$ of
$p_j$, numbering from zero, and answers zero off this path. Variant $\ell$
adds one modulo $k$ just at its length-$\ell$ prefix. Thus a pair inside a
group differs on the same labels in both systems. This proves agreement
on all restrictions.

In $R$ the all-zero transcript must read every label, or some base and
its corresponding variant would remain together. Reading all labels
suffices. In $P$ start with the empty prefix and append each successive
reply to obtain the next query label. Stop after $D$ queries or when the
prefix is absent. Two candidates from a common group follow the base path
up to the earliest position changed by either of them, and separate there.
Hence every leaf is compatible. On a base input all $D$ queries along its
path are necessary to exclude its $D$ variants. This proves $Q_P=D$ and
equality in \eqref{eq:levels}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=0.85cm,
  labelnode/.style={draw=sea,fill=mist,rounded corners=2pt,minimum width=11mm,
      minimum height=6mm,font=\small\ttfamily,text=ink},
  leveltext/.style={font=\small\sffamily,text=slate,anchor=west}]
\draw[slate,thick] (0,0)--(-2,-1.25)--(-3,-2.5)
 (-2,-1.25)--(-1,-2.5) (0,0)--(2,-1.25)--(2,-2.5);
\node[labelnode] at (0,0) {$\varnothing$};
\node[labelnode] at (-2,-1.25) {0};
\node[labelnode] at (2,-1.25) {1};
\node[labelnode] at (-3,-2.5) {00};
\node[labelnode] at (-1,-2.5) {01};
\node[labelnode] at (2,-2.5) {10};
\node[leveltext] at (3.3,0) {1 label at level 0};
\node[leveltext] at (3.3,-1.25) {2 labels at level 1};
\node[leveltext] at (3.3,-2.5) {3 labels at level 2};
\end{tikzpicture}
\caption{The query labels in Theorem~\ref{thm:width} for $k=2$, $D=3$ and
$r=3$. The base words are $000$, $100$ and $010$. The $P$-strategy
uses at most three labels on a path. The all-zero $R$-transcript needs
all six.}\label{fig:prefix}
\end{figure}

The extremal task here may vary with the parameters. In particular,
Proposition~\ref{prop:binary} can give a stronger bound for a specified
conflict graph. We next keep exact identification as the task and examine
what happens when the identities attached to the differences are discarded.

\section{Exact identification from binary tables}\label{sec:binary}
Let $B\subseteq\{0,1\}^m$ have $N\ge2$ distinct rows. The observer knows
$B$, and the task is to identify the unknown row by reading individual
coordinates at unit cost. Write $F(B)$ and $Q(B)$ for the fixed and adaptive
optima. Counting leaves and splitting a nonsingleton set of rows at a
nonconstant bit give
\begin{equation}\label{eq:range}
              \lceil\log_2 N\rceil\le Q(B)\le\min\{m,N-1\}.
\end{equation}
These bounds apply to a known table of possible objects. They require no
learning of the table itself.

\subsection{The range for a common fixed problem}
For a tree on $N$ vertices, one binary column per edge records the side of
its cut. This is the edge-query model of tree search \cite{op}. The
corresponding tables also arise as extremal systems of VC dimension one
\cite{mr}. We give a construction to specify the full range in
\eqref{eq:range} while preserving the number of different records on
every projection.

\begin{proposition}\label{prop:tree}
For every integer $d$ between $\lceil\log_2 N\rceil$ and $N-1$ there is
an $N$-row table with $m=N-1$ columns, $Q=d$, all singleton supports
minimal, and exactly $|J|+1$ records on each set $J$ of columns.
\end{proposition}
\begin{proof}
Take a rooted full binary tree of height $d$ with $N$ leaves and a leftmost
branch of length $d$. Start with that branch and a right leaf at each of
its internal vertices. Split leaves at depths less than $d$ until there
are $N$ leaves. This is possible since $d+1\le N\le 2^d$.
Rows are leaves. The column for an internal vertex $v$ tests membership in
its right child's subtree. Descending from the root gives depth $d$.

For each $v$ the leftmost leaves of its two children differ only at $v$.
Thus all columns are necessary in a fixed design. The leftmost leaf of the
whole tree belongs to $d$ such pairs, forcing $d$ queries on its path.
Join the two leaves of each designated pair by an edge labeled $v$.
This graph on the rows is a tree, since at each internal vertex the
construction joins two disjoint child trees by a single edge. Each column
changes only across its own edge. Deleting the edges in $J$ leaves
$|J|+1$ components, and two rows have the same projection precisely when
they lie in the same component.
\end{proof}

\subsection{Remembering every difference count}
For nonempty $S\subseteq[m]=\{1,\ldots,m\}$ define
\[
 h_B(S)=\#\bigl\{\{u,v\}\subseteq B:\ u\ne v,\ \supp(u\oplus v)=S\bigr\}.
\]
Call two tables of the same size \emph{homometric} if all these counts
agree. This is equality of their difference data in $\FF_2^m$, or
equivalently equality of their $2$-decks under translation
\cite{grimm,pebody}. No relabeling of the columns is allowed.
For each $J$ let $n_J(a)=|\{u\in B:u|_J=a\}|$. Then
\begin{equation}\label{eq:collision}
          \sum_a\binom{n_J(a)}2=\sum_{\varnothing\ne S\subseteq[m]\setminus J} h_B(S).
\end{equation}
Indeed a pair collides exactly when it differs only outside $J$.
Subset inversion recovers $h_B$ from all the left sides, by subtracting
the contributions from proper subsets in increasing order of size.
Thus homometry fixes every projected pair count and every fixed design.

The construction uses a known family of lines. When all directions
are used, the points of the second table, after forgetting direction
labels and interchanging the two coordinates, form the planar
even-characteristic Kakeya set in Saraf and Sudan
\cite[Sec.~3, pp.~378--379]{ss}, who credit the construction in this
case to work with Kopparty. The use of labeled translates to match
difference counts is related to Pebody's coset construction
\cite[Theorem~2 and Corollary~3]{pebody}. We retain each incidence
separately and choose binary coordinates so that the two tables force
different numbers of adaptive queries.

\begin{theorem}[Homometric tables at the depth extremes]\label{thm:plane}
Let $d\ge1$ be an integer, $q=2^d$ and $t\in\{1,\ldots,q\}$.
There are homometric binary tables
$B_0,B_1$ on $N=q(t+1)$ rows and $m=t+2d$ columns with
\[
      F(B_0)=F(B_1)=Q(B_0)=t+2d,\qquad Q(B_1)=2d+1 .
\]
For $t=q$ these depths attain both ends of \eqref{eq:range}. The smaller
depth is attained in two rounds. For $t=q$, the gap $q-1$ and ratio
$(q+2d)/(2d+1)$ are maximal for these $N,m$ even among arbitrary pairs of
binary tables of those dimensions.
\end{theorem}

\begin{proof}
\emph{Rows and columns.}
Choose a basis of $\FF_q$ over $\FF_2$ and a set $A\subseteq\FF_q$ of
size $t$ containing zero. For $c\in\{0,1\}$ take the following labeled
points, keeping the direction as part of the row even at intersections.
\[
 \begin{array}{ll}
    (a,x,y),\quad y=ax+ca^2, & a\in A,\ x\in\FF_q,\\[2pt]
    (\infty,0,y), & y\in\FF_q .
 \end{array}
\]
Write $\pi(y)$ for the sum modulo two of the $d$ coordinates of $y$.
The binary columns of $B_c$ are the $2d$ coordinates of $x,y$, the $t-1$
bits $\ind_{\{a=b\}}$ for $b\in A\setminus\{0\}$, and the single bit
\[
                    \rho=\ind_{\{a=\infty\}}\oplus\pi(y).
\]
From all columns we recover the vertical indicator, and then the direction,
including $a=0$. All $q(t+1)$ rows are therefore distinct.

\emph{The difference counts.}
First use the plain vertical indicator in place of $\rho$. Within any one
direction a translation cancels from every difference. For two distinct
directions the two underlying one-dimensional linear subspaces are
complementary in $\FF_q^2$. Consequently the sum map from their two affine
lines to $\FF_q^2$ is bijective. As the two points vary, every difference
of point coordinates occurs exactly once for this pair of directions.
The differences of the indicator bits depend only on the directions.
Summing over the directions proves equality of the full difference counts.
Replacing the vertical bit by $\rho$ applies the same invertible binary
linear map to the differences in both tables, preserving this equality.
An invertible change of coordinates need not preserve query depth.
We work directly with the transformed columns in both depth calculations.

\emph{Forced coordinates.}
In $B_0$ the horizontal origin gives the zero row. Every unit vector also
occurs. The horizontal line gives the $x$-units, the other finite lines at
the origin give the nonzero direction indicators, and the vertical origin
gives the $\rho$-unit. Each vertical point whose $y$ has one nonzero bit
has $\rho=0$, giving the $y$-units. Thus a strategy on the zero row must
read every coordinate. Equality of the difference counts forces every
singleton support in $B_1$ as well, proving both fixed claims.
The horizontal and vertical lines are unchanged in $B_1$, so its zero row
still requires at least $2d+1$ queries.

\emph{A two-round strategy.}
In $B_1$ first read the $2d$ point coordinates. If $x\ne0$ the direction
is finite and satisfies $a^2+xa+y=0$. There are at most two roots in $A$.
If two remain, at least one is nonzero and its indicator separates them.
When $x=0$, the map $a\mapsto a^2$ is bijective on $\FF_q$,
since two equal squares in characteristic two have equal roots. Thus there is
at most one finite possibility in addition to the vertical one. Read
$\rho$ if needed. This proves the depth. For $t=q$ we have
$2^{2d}<q(q+1)\le 2^{2d+1}$ and $m\le N-1$, giving the final assertions.
\end{proof}

\begin{example}[Where the collisions occur]\label{ex:field}
Put $A=\FF_4$ and order both point coordinates as $0,1,\alpha,\alpha+1$
with $\alpha^2=\alpha+1$. Projecting to $(x,y)$ gives the following
multiplicities, with $x$ indexing the rows and $y$ the columns.
\[
 M_0=\begin{pmatrix}
 5&1&1&1\\ 1&1&1&1\\ 1&1&1&1\\ 1&1&1&1
 \end{pmatrix},
 \qquad
 M_1=\begin{pmatrix}
 2&2&2&2\\ 2&2&0&0\\ 2&0&0&2\\ 2&0&2&0
 \end{pmatrix}.
\]
One fiber of size five and ten fibers of size two both give ten colliding
pairs. In the second table a single extra coordinate can resolve any
observed collision. The depths are eight and five.
\end{example}

\subsection{Remembering all fiber sizes}
Keep for each labeled $J$ the multiset $\mathcal M_B(J)$ of positive
$n_J(a)$, forgetting which record $a$ has which size. These data determine
the left side of \eqref{eq:collision}. Example~\ref{ex:field} shows that
the converse fails. Even this extra information leaves the adaptive cost
undetermined.

\begin{proposition}[Five columns]\label{prop:sizes}
Two binary tables $E_0,E_1$ with twelve rows and five columns can satisfy
$\mathcal M_{E_0}(J)=\mathcal M_{E_1}(J)$ for every $J$ and still have
\[
 F(E_0)=F(E_1)=Q(E_0)=5,\qquad Q(E_1)=4.
\]
Thus both extremes in \eqref{eq:range} occur with the same projection profiles.
\end{proposition}
\begin{proof}
Use columns $(a,b,u,v,w)$ and put $z=u+2v+4w$. Include exactly the
rows described by the following conditions, for $c=0,1$.
\[
\begin{array}{c|ccccc}
 z & 0 & 4 & 5 & 6 & 7\\ \hline
 \text{condition for } E_c & a\oplus b=c & \text{all }(a,b) &
 a=0 & b=0 & a=1
\end{array}
\]
Fix a partial observation of the bits of $z$, and let $L$ be its set
of possible tags in the table. Only the tag $0$ depends on $c$. If it
is absent, or if either $a$ or $b$ is hidden, the observed counts do
not change. Otherwise the fiber sizes for the four pairs $(a,b)$ are
sums of the condition indicators over $L$. If $6\notin L$, flipping $b$
exchanges the parity conditions and preserves every other summand.
If $0,6\in L$, both $v$ and $w$ are hidden. Thus $5$ and $7$ occur
together or are both absent. Their combined contribution is independent
of $a$, so flipping $a$ works. This proves equality of the multisets.

In $E_0$ the row with $ab=00$ and $z=4$ has all five one-bit neighbors.
It forces depth five and makes every column necessary in a fixed design.
The equal profiles give the same fixed requirement for $E_1$. In $E_1$
read $a,b$ first. The remaining tags are
\[
\begin{array}{c|cccc}
 ab & 00&01&10&11\\ \hline
 z&\{4,5,6\}&\{0,4,5\}&\{0,4,6,7\}&\{4,7\}.
\end{array}
\]
In the four-element case read $v$, then $w$ to distinguish $0,4$ or
$u$ to distinguish $6,7$. For at most three distinct possibilities, any
nonconstant bit leaves at most two possibilities. Four queries suffice
and are necessary since $12>2^3$.
\end{proof}

\lead{Retaining triple information as well}
For a binary table, its translation $k$-deck counts the $k$-element
subsets of rows in each translation class in the binary cube
\cite{pebody}. One can preserve the $3$-deck as well as all projection
profiles and still change the depth.

\begin{proposition}[Seven columns]\label{prop:seven}
There are two $24$-row binary tables $C_0,C_1$ with seven columns such
that $\mathcal M_{C_0}(J)=\mathcal M_{C_1}(J)$ for every $J$ and the
translation $3$-decks agree, yet $Q(C_0)=5$ and $Q(C_1)=6$.
Their translation $4$-decks differ.
\end{proposition}
\begin{proof}
Use columns $(a,b,d,u,v,w,t)$ and abbreviate $z=u+2v+4w+8t$.
For $c=0,1$ allow only the following values of $z$, taking all triples
$(a,b,d)$ satisfying the indicated condition.
\[
\begin{array}{c|cccccc}
 z & 0&1&2&4&6&8\\ \hline
 \text{condition}& a=1 &d=0 &a\oplus b\oplus d=c&b=0 &b=1 &a=0
\end{array}
\]
Each value contributes four rows. The only changing condition occurs at
$z=2$.

\emph{Projection profiles.}
Fix the observed bits of $z$ and let $L$ be the allowed values consistent
with them. If one of $a,b,d$ is unobserved, the parity condition contributes
the same number of rows to each partial triple for both values of $c$.
Suppose all three are observed. For a given triple the fiber size is the
sum of the condition indicators over $L$. We need only consider $2\in L$.
If $1\notin L$, flipping $d$ exchanges the two parity conditions without
affecting any other summand. If $1,2\in L$, both $u$ and $v$ must be
unobserved. Then $4$ and $6$ are either both present or both absent, as
they differ only at $v$. Their combined contribution is independent of
$b$. Flipping $b$ now exchanges the parity conditions and preserves the
remaining sum. This gives a permutation of the sizes for each fixed partial
record of $z$, proving the multiset claim.

\emph{Translation decks.}
Group triples of rows according to the set of tags they use. If tag $2$
is absent the two tables agree on that group. Otherwise the at most two
other tags impose conditions on at most two of $a,b,d$. Flipping an
unused one of those three bits translates the selected slices of one
table onto those of the other. This pairs the triples by translation
class. In contrast, the four rows of $C_1$ with $abd=100$ and tags
$0,1,2,4$ have no translate in $C_0$. A tag shift $s$ under bitwise XOR
must itself be a permitted tag because $0$ occurs. Each nonzero choice
$s=1,2,4,6,8$ sends at least one of $0,1,2,4$ to a forbidden tag.
With zero tag shift the conditions at $0,1,4$ force the same triple $100$,
which violates the parity condition of $C_0$ at tag $2$.

\emph{Depth of $C_1$.}
At the row $(a,b,d)=(1,0,0)$, $z=0$, there are neighbors differing in
just $b,d,u,v,w$, respectively. Each of these five columns is forced on
that row. The row $(0,0,0)$ with $z=8$ differs only in $a,t$, forcing at
least one more query. Conversely dropping $t$ merges only the possible
$z$-values $0$ and $8$, which require opposite values of $a$. The remaining
six columns suffice.

\emph{Depth of $C_0$.}
The leaf bound gives five. First read $a,b$. When $ab=00$, read $t$.
If $t=1$ then $z=8$ and one reads $d$. If $t=0$, read $w$. A one gives
$z=4$ and one reads $d$. A zero leaves $z=1,2$ with $d=0$, distinguished
by $u$. For $ab\ne00$ read $d$ as the third bit. The possible values are
\[
\begin{array}{c|cccccc}
 abd&100&010&110&101&011&111\\ \hline
 z&\{0,1,4\}&\{1,6,8\}&\{0,1,2,6\}&\{0,2,4\}&\{2,6,8\}&\{0,6\}.
\end{array}
\]
Any set of at most three distinct strings can be identified in two queries
by splitting at nonconstant bits. For $\{0,1,2,6\}$ read $v$ and then
$u$ if $v=0$, or $w$ if $v=1$. Thus five queries suffice.

\end{proof}

\begin{corollary}[Products]\label{cor:products}
For each positive integer $p$, there are tables with identical projection
profiles and depths $4p,5p$ on $5p$ columns, and such tables with depths
$5p,6p$ on $7p$ columns.
\end{corollary}
\begin{proof}
Take $p$ independent copies of the respective tables on disjoint coordinates. Fiber sizes multiply,
with multiplicity, so the projection profiles still agree. The depth adds
by the deterministic direct sum principle \cite{jks}. Indeed, interleaved
coordinate queries always leave a product of surviving sets. In the queried
factor choose a possible reply decreasing its remaining optimal depth by
at most one, using \eqref{eq:adaptive}. The sum of the remaining depths
can decrease by at most one per query and must reach zero. Solving the
factors consecutively attains this bound.
\end{proof}

\section{Consequences and finite checks}\label{sec:end}
The fixed problem admits two equivalent descriptions. Intersections of
kernels give states on which to optimize, and minimal supports give the
obstructions a design must meet. For adaptive comparison, the decisive
additional information is how the obstructions are attached to candidates.
Keeping that attachment for every minimal conflict gives the sharp
comparison in Theorem~\ref{thm:ratio}. For exact identification these data determine the adaptive optimum. Aggregating by coordinates alone loses information
about which conflicts survive together after a particular reply.
In Theorem~\ref{thm:plane}, the
cost ratio grows without bound even though every projected pair count
agrees. Corollary~\ref{cor:products} shows that even the full collection
of fiber sizes permits an unbounded additive gap.

\lead{Reproducibility}
The source ends with a standalone Python program. The preceding proofs
are independent of the following checks.
\begin{enumerate}[label=(\roman*)]
\item On four candidates we checked all $113$ nonempty conflict antichains
against all $15^3$ triples of partitions at prices $(1,2,4)$. Of $381\,375$
instances, $351\,878$ are feasible. Grouping them by task and support of
each minimal conflict gives $38\,315$ classes. Six have varying costs.
All satisfy $Q_{\max}\le 1+r(Q_{\min}-1)$ by direct computation,
as predicted by \eqref{eq:sim}. We also checked the one-sided version
for all $982\,937$ ordered pairs of feasible classes satisfying
\eqref{eq:dominance} within a common task, including equal classes.
\item For $1\le d\le5$ and $1\le t\le q$ we took $A$ with encodings
$0,\ldots,t-1$ and checked all difference counts, forced unit vectors
and second-round splits. For $d\le3$ we also computed both depths by
\eqref{eq:adaptive}.
\item We checked every subset of the four-dimensional binary cube with
at least two elements. The $65\,519$ tables fall into $4\,262$ classes
under equality of all labeled projection profiles. No class contained
two different depths. This finite computation also covers smaller widths
by padding with constant columns.
\item We compared the $32$ projections of the five-column pair and the
$128$ projections of the seven-column pair. The computed depths were
$(5,4)$ and $(5,6)$, respectively. For the latter pair we also compared
the $3$- and $4$-decks, representing a translation class by the least
sorted tuple obtained by translating a member to zero.
\end{enumerate}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.
\end{document}